\documentclass[a4paper,11pt]{article}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[textwidth=16.8cm,top=22mm,bottom=24mm,footskip=12mm]{geometry}
\definecolor{ink}{RGB}{16,66,103}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Catalytic Unitary Transposition with d+1 or 2d+1 Queries per Use},pdfauthor={Yu-Ao Chen}}
\newcommand{\ket}[1]{|#1\rangle}

\newcommand{\SU}{\mathrm{SU}}
\newcommand{\T}{\mathsf T}
\newcommand{\pa}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ue}{T_d}
\newcommand{\uc}{T_d^{\mathrm{cl}}}
\newcommand{\Tseq}{T_d^{\mathrm{seq}}}
\begin{document}
\begin{center}
{\Large\bfseries Catalytic Unitary Transposition\\[3pt]with \(\boldsymbol{d+1}\) or \(\boldsymbol{2d+1}\) Queries per Use\par}
\smallskip
Yu-Ao Chen \quad \href{mailto:chenyuao@buaa.edu.cn}{\small\texttt{chenyuao@buaa.edu.cn}}\par
{\small\itshape School of Software, Beihang University\par}
{\small December 31, 2026\par}
\end{center}

How much of the cost of transposing an unknown \(U\in\SU(d)\) can we pay before
the input arrives? For one input, Zhang et al.~\cite{ztw} obtained
\(\ue=(1/4+o(1))d\ln d\) queries with disposable memory and
\(\uc=(1/2+o(1))d\ln d\) with all auxiliaries reset.
Catalysts are known for qubits~\cite{ysm}
(\(U^\T=\sigma_y U^\dagger\sigma_y\)) and qutrits~\cite{qutrit}.
We address the questions in Refs.~\cite[Appendix D.4]{ztw} and~\cite[Sec.~8]{total}
and quantify the price of optimal processing.

We count single-port forward calls in finite circuits of fixed causal order, taking the maximum over structural branches. Preparation precedes the input. All other gates are independent of \(U\).

\begin{theorem}\label{thm}
For each \(d\ge2\), \(p\) queries suffice to prepare a pure program and \(q\) more to implement
\begin{equation}\label{eq:target}
 \ket{\psi}\ket{c(U)}\ket{0}\longmapsto U^\T\ket{\psi}\ket{c(U)}\ket{0}
\end{equation}
for every \(U\in\SU(d)\) and every input, including inputs entangled with a reference.
Either pair of costs is achievable.
\begin{equation}\label{cost}
\begin{array}{lll}
\text{One column} & p_1=d(d-1)/2, & q_1=d+1,\\
\text{Two columns} & p_2\le d\log_2 d+O(d), & q_2=2d+1 .
\end{array}
\end{equation}
At \(q=d+1\), any exact deterministic protocol requires
\(p=\Omega(d^{10/7})\), even if it may consume the program and discard memory.
At \(q=2d+1\), the optimal preparation cost is \(\Theta(d\ln d)\).
\end{theorem}

The minimum \(q=d+1\)~\cite[Theorem 3]{qutrit} is below the clean single-use
bound \(\uc\ge2d+1\) for \(d\ge3\)~\cite{ztw,oym}.
The first use gives \(p+q\ge\ue\), settling the lower bound at \(2d+1\).
At \(d+1\) each processing call must maximize the mean advance of a marked
box in the flow of Ref.~\cite{total}. This fixes the local weights.
For both upper bounds, adding full columns preserves the program since \(\det U=1\).

\begin{corollary}\label{cor:successive}
Let \(\Tseq(m)\) be the minimum query count for \(m\ge1\) successive inputs
with a fixed schedule and arbitrary finite memory, delivering each output
before the next input arrives. Then
\[
 \ue+(m-1)(d+1)\le\Tseq(m)\le
 \min\{p_1+m(d+1),\,p_2+m(2d+1)\}.
\]
Thus \(\Tseq(m)=\Theta(d\ln d+md)\), with limiting cost \(d+1\) per input at fixed \(d\).
\end{corollary}
\begin{proof}
The first output costs at least \(\ue\). Fixing all earlier inputs as in
Ref.~\cite{qubit} leaves a prepared program, so each later output costs at least
\(d+1\). Reuse gives the upper bound.
\end{proof}

\section*{Flows}
We use the local rules of Ref.~\cite[Definition 2]{total}.
Write \(D_H\) for the irreducible representation on \(V_H\) of dimension \(d_H\).
After \(i\) calls a node is an edge \(P\to P+X\) of Young diagrams
with at most \(d\) rows, where \(|P|=d-1+i\) and \(X\) is the mark.
Each query groups paths \(P\to R\to\nu\) by \(P,\nu\), marking the first box
on input and the second on output. A unique path passes its weight.
With two paths, order both sides by increasing content (column minus row)
of the mark. For gap \(\delta\ge2\), the vector amplitudes obey
\begin{equation}\label{rot}
 \binom{a'}{b'}=S_\delta\binom a b,\qquad
 S_\delta=\frac1\delta
 \begin{pmatrix}\sqrt{\delta^2-1}&-1\\1&\sqrt{\delta^2-1}\end{pmatrix}.
\end{equation}
Squared norms add over independent blocks and balance at each internal node.

\section*{Why \(d+1\) queries require more preparation}

Set \(q=d+1\). Purify and pad the two stages separately, keeping all discarded
registers and routing unused calls to dummy inputs~\cite[Appendix A.2]{ztw}.
Apply Ref.~\cite[Lemma 5]{total} to all \(p+q\) queries, with the data half of
a Bell pair idle during preparation. Use the actual path vectors of that proof,
with virtual correction \(U_B^\dagger\) on the reference \(B\).

\pa{Saturation}The mean increment of the marked content \(c\) equals the
Haar-averaged expectation of the swap of \(B\) and the query port \(Q\).
Indeed, for \(D=\operatorname{diag}(x,y)\) and \(\delta=y-x\), the increment
operator in the input path basis is precisely Young's swap matrix~\cite[Sec.~2.2]{total},
\[
 S_\delta^* D S_\delta-D
 =\frac1\delta\begin{pmatrix}1&\sqrt{\delta^2-1}\\ \sqrt{\delta^2-1}&-1\end{pmatrix}.
\]
A single path gives \(+1\) in a row and \(-1\) in a column. The swap preserves
each old representation copy and total diagram, so its expectation sums over the blocks.
Starting at \(c=1-d\), each preparation call gains \(1/d\) in mean
since the unprojected state on \(BQ\) is \(I_B/d\otimes\rho_Q(U)\).

Exactness leaves the corrected Bell pair in product with an environment.
Thus conditional on each final left diagram \(P\) of size \(b=p+2d\), the mark
has law~\cite[Eqs.~(8), (13)]{total}
\(\Pr(X)=d_{P+X}/(d\,d_P)=(1+c(X)/d)\pi(X)\), where \(\pi\) is Plancherel growth. A formal box at \(-d\) has zero Weyl weight~\cite[Eq.~(3.33)]{grinko}.
Since \(\mathbb E_\pi c=0\) and \(\mathbb E_\pi c^2=b\)~\cite[(5.5)--(5.7)]{kerov},
\(\mathbb E c=b/d\) and \(\mathbb E(c_-)^2\le b\), where \(u_\pm=\max\{\pm u,0\}\).
Processing must gain \(b/d-(1-d+p/d)=d+1\). Hence every occupied processing block
lies in the \(+1\) eigenspace. Its low and high input fractions are
\((1\pm1/\delta)/2\), reversed on output, including a single row path at \(\delta=1\).

\pa{Two bounds on the gaps}After \(t\) processing calls let \(X_t=c+q-t\).
Its mean stays at \(b/d\). For integer \(h\) set \(f_h(u)=(h-u)_+(h-u-1)_+\).
In a block with shifted contents \(x<y=x+\delta\), the outputs lie at \(x-1,y-1\).
For \(0<r=h-x<\delta\) the change per unit weight is
\(((\delta-1)r(r+1)-(\delta+1)r(r-1))/(2\delta)\).
Outside this range it vanishes, since both distributions have equal first and second moments. Hence
\begin{equation}\label{tent}
 \Delta f_h=\frac{(h-x)_+(y-h)_+}{\delta},\qquad
 \sum_{h\in\mathbb Z}\Delta f_h=\frac{\delta^2-1}{6}.
\end{equation}
Suppose \(p=o(d^{10/7})\) along a sequence. Taking \(h=1\) gives
\(\mathbb E(X_t)_-^2\le\mathbb E f_1(X_q)\le2b\), so
\(\mathbb E|X_t|\le b/d+2\sqrt{2b}\).
In the first \(\lfloor d/2\rfloor\) steps select blocks with \(x,y\) in
\([-R,R]\), \(R=\lceil32\sqrt b\rceil=o(d)\).
Each excluded block has at least half its weight at \(x<-R\) on input or \(y-1\ge R\)
on output. Thus Markov's inequality excludes at most
\(4(b/d+2\sqrt{2b})/R<1/2\) per layer for large \(d\).
The selected weights satisfy \(\sum w=\Theta(d)\).

Sum Eq.~\eqref{tent} over \(|h|\le R\) and telescope in time.
Each final expectation is \(O(R^2+b)\). Nonnegativity gives
\(\sum w\delta^2=O(Rb+d)=O(b^{3/2})\).
The selected boxes have \(c\le R-d/2\), hence row at least \(d/3\)
and column at most \(K=3(b+1)/d\). Clip the column index at \(K\).
Its mean increment is the clipped column difference divided by \(\delta\),
nonnegative everywhere and at least \(1/\delta\) on selected blocks
since the higher content is strictly farther right.
Thus \(\sum w/\delta\le K\). H\"older gives the contradiction
\[
 \Big(\sum w\Big)^3\le \Big(\sum w\delta^2\Big)\Big(\sum w/\delta\Big)^2
 =O(b^{7/2}/d^2)=o(d^3).
\]

\section*{Returning the program}
Renumber layers \(p,\ldots,p+q\) from \(0\) to \(q\). Use one summand of the storage state in Ref.~\cite[Eq.~(12)]{bisio}.

\begin{lemma}\label{ends}
Let \(\lambda\) be a \(p\)-box diagram, \(\rho=\lambda+(1^d)\),
\(\mu=\rho+(r^d)\), where \((r^d)=(r,\ldots,r)\), \(r=1,2\).
For the row-vectorized program
\(\operatorname{vec}D_\lambda(U)/\sqrt{d_\lambda}\), Eq.~\eqref{eq:target}
with \(q=rd+1\) follows from a flow with endpoint weights
\begin{equation}\label{twoends}
 w_{\rm in}(P\to\rho)=\frac{d_P}{d\,d_\lambda},\qquad
 w_{\rm out}(\mu\to R)=\frac{d_R}{d\,d_\lambda}
\end{equation}
on all such edges, and zero elsewhere.
\end{lemma}
\begin{proof}
Apply \(U^{\otimes p}\) to half a normalized Bell pair in a Schur--Weyl copy of
\(V_\lambda\) and undo the embedding. On \(\SU(d)\), \(D_\lambda=D_\rho=D_\mu\).
To start the induction of Ref.~\cite[Lemma 6]{total}, the virtual correction
on \(B\) puts \(\bar U\) on the data. Couple the active program half and data in
\(V_\rho\otimes\overline{\mathbb C^d}=\bigoplus_{P\to\rho}V_P\).
On branch \(P\) this gives \(D_P(U)\) acting on the seed at \(U=I\).
At the identity the coupled halves are maximally mixed, giving the first ratio.
Invariance of the two Bell pairs under
\(D_\rho(g)\otimes\bar g\otimes g\otimes\overline{D_\rho(g)}\)
makes the seed marginal on \(V_P\otimes B\) that weight times the normalized
projector onto its unique \(V_\rho\), as in Eq.~(10) there.
The second ratio gives \(I/(d\,d_\lambda)\) on \(V_\mu\otimes B\).
Choose its terminal purification to be the original pairs with zero scratch.
Restore \(D_\mu(U)\) and undo the correction. Matching Bell coefficients gives Eq.~\eqref{eq:target}.
\end{proof}

\section*{One column}
Take \(r=1\) and the staircase \(\lambda=(d-1,\ldots,0)\) of size \(p_1\).
The same rule works for any strictly decreasing \(\lambda\). Add one box per row to \(\rho\)
in order \(\sigma\), marking successive additions. Set \(x_i=i-\lambda_i\) and use
\begin{equation}\label{perm}
 \Pr(\sigma)=\frac1{d!}\prod_{a<b} r_{\sigma_a\sigma_b},
 \qquad r_{ij}=1+\frac1{x_i-x_j}.
\end{equation}
The products sum to \(m!\) on any \(m\) distinct coordinates~\cite[Eq.~(53), \(c=1\)]{bbc}
and are positive here. The first and last rows have laws \(d^{-1}\prod_{j\ne i}r_{ij}\)
and \(d^{-1}\prod_{j\ne i}r_{ji}\), exactly Eq.~\eqref{twoends} by Weyl's formula.
At the first and last calls use same-row paths through \(\rho\) and \(\mu\), respectively.
Exchanging adjacent rows \(i<j\) changes only their mutual factor,
giving the saturated fractions \((1\pm1/(x_j-x_i))/2\) in content order
(\(j\) first). Equation~\eqref{rot} exchanges their positive square roots.
All layers agree as marginals of the same distribution.

\section*{Two columns}
For \(d<119\) pad the staircase by applying \(U^{\otimes d}\) to the antisymmetric
unit vector. Otherwise take \(r=2\). We release weight onto a chain, move
it between columns by sweeps and collect it by reflection.

\pa{The diagram}Partition \(d\) into a palindrome of \(J-1\) widths \(g_i\).
From each end take \(2^i+1\) for \(1\le i\le H\), maximizing \(H\) subject to
a remainder \(R\ge3g_H\). Then \(H\ge4\) and \(R<5(2g_H-1)\).
Split \(R\) evenly (up to symmetric rounding) into three widths if \(R<5g_H\),
five otherwise. These lie in \([g_H,2g_H-1]\), so each width is at most twice
either neighbor minus one.
Put \(g_i=0\) outside the list and \(b_j=\sum_{i\le j}g_i\).
Give \(\lambda\) columns of heights \(d-b_j\), \(1\le j\le J-2\).
Symmetry gives \(p_2=(J-2)d/2\le(H+2)d\le d\log_2 d\) since \(d\ge5g_H\).

In \(\rho\) fix the full column and
number the others \(1,\ldots,J\), including two empty ones. Extend column
\(j\) from \(d-b_j\) to \(d-b_{j-2}\) before starting the next.
The main edge on layer \(i\) is \(H_{i-1}\to H_i\), with \(H_0=\rho\) and
\(H_{2d}=\mu\). Write \((t,L,N,M)=(g_{j-2},g_{j-1},g_j,g_{j+1})\).
Column \(j\) has \(n=L+N\) edges starting on layer \(\tau+1\), with
\(\tau=b_{j-2}+b_{j-1}\).

\pa{Release}Represent a diagram \(H\) by \(\mathcal X=\{H_a+d-a:1\le a\le d\}\).
Adding a box of content \(z-d\) moves \(z-1\) to \(z\). The vacancies of
\(\rho\) in \([1,d+J]\) are \(j+b_j\) for \(1\le j\le J\).
Column \(j\) moves its vacancy left \(n\) steps. Weyl's removal weights are
\begin{equation}\label{weyl}
 \alpha_x(\mathcal X)=\frac1d\prod_{u\in\mathcal X\setminus\{x\}}\left(1-\frac1{x-u}\right).
\end{equation}
The initial marks are \(1\) and \(j+b_j+1\) for \(1\le j\le J-2\).
When filling \(z\) at step \(i\), route each surviving mark \(x\) on box \(X\)
via \(H_{i-1}-X\to H_{i-1}\to H_i\).
Equation~\eqref{rot} releases \(1/(x-z)^2\) to the main edge.
The fraction \(1-1/(x-z)^2\) retaining \(X\) is the ratio of new to old weights
in Eq.~\eqref{weyl} under \(z-1\mapsto z\).
Both orders are legal until adjacency forces full release, at the first step
of column \(j\) for \(j+b_j+1\) and the last of column 1 for \(x=1\).

\pa{Collection}The complement \((H^\vee)_a=J+2-H_{d+1-a}\) preserves dimension,
maps \(H_i\) to \(H_{2d-i}\) and turns removals into additions.
Reverse the release blocks under this map. Reversing content order conjugates
\(S_\delta^{-1}\) to \(S_\delta\), so at query \(i+1\) layer \(i\) supplies
the weight released on layer \(2d+1-i\).

Let \(E(k)\) be cumulative release through step \(k\) of column \(j\), \(e=E(n)\).
Primes denote column \(J+1-j\). Cumulative collection is \(Q(k)=e'-E'(n-k)\).
If weight \(B\) arrives from the previous column, send \(A=B+e-e'\) to the next. Starting at \(B=0\) gives
\(A=B'\) and final \(A=0\) by symmetry.

\pa{Sweeps}For every \(j<J\) use the same clipped line
\[
 f_i=\min\{N,\max\{0,i\}\},\qquad
 D(a,b)=\sum_{i=a}^b(f_i-\bar f_{a:b})^2,\qquad D_*=D(-L,N+M),
\]
where the bar denotes the interval mean and an empty sum is zero.
For \(1-L\le x\le N,\ 1\le y\le N+M,\ x\le y\), consider columns \(j,j+1\)
with \(b_{j-1}+x,b_{j-1}+y\) places vacant out of \(d\), earlier columns finished and later
ones untouched. Add a box in each column at the two-box block of query
\(\tau+2+(N-x)+(N+M-y)\). The content gap is \(\delta=y+1-x\).

In Ref.~\cite[Eqs.~(B1)--(B2)]{ztw} shift both coordinates by \(b_{j-1}\),
setting \(e_{b_{j-1}+i}=f_i-f_{i-1}\). The numerators in (B2) telescope to
\((\delta+1)(\bar f_{x-1:y}-f_{x-1})\) and \(\delta(f_y-\bar f_{x:y})\).
Thus the inputs are the losses \(D(x-1,y)-D(x,y)\) and \(D(x,y)-D(x,y-1)\)
from deleting left then right. The outputs delete right then left, each loss
staying with its column. They feed \((x,y-1)\) and \((x-1,y)\) in column order
one call later. The diagonal turns from \(j\) to \(j+1\).

Constancy makes the unused input at \(x=N\) and output at \(y=1\) zero.
The first input at \((N+1-k,N+M)\) uses main edge \(k\) of \(j\) at query
\(\tau+k+1\). The second output at \((1-L,N+M+1-k)\) reaches main edge \(k\)
of \(j+1\) on layer \(\tau+n+k\). Both boundaries sum to \(D_*\) by telescoping, so scale by \(A/D_*\).

\pa{Balance}Reflection reverses the clipped line up to sign and translation.
Telescoping gives the fractions sent and received through step \(k\),
\(I(k)=D(N-k,N+M)/D_*\) and \(V(k)=1-I'(n-k)\).
Omitting zero-mass terms, we need
\begin{equation}\label{surplus}
 \Delta(k)=B V(k)+E(k)-Q(k)-A I(k)\ge0 .
\end{equation}
At layer \(\tau+k\) main edge \(k\) receives the previous surplus, the release
and the incoming sweep. After collection and the outgoing sweep at the next
call, pass the surplus along the unique same-column path.
Since \(\Delta(0)=\Delta(n)=0\) and \(\Delta(k)=\Delta'(n-k)\), it suffices
to check \(1\le k\le N\) in each column.

\pa{Available weight}Relative to the vacancy \(j+b_j\) of any interior column (\(LN>0\)),
all surviving weights \(w_x\) lie at \(x>0\).
Multiplying survival factors at distances \(x,\ldots,x+k-1\) and reflecting gives
\[
 E(k)=\sum_{x>0}\frac{k w_x}{x(x+k-1)}\ge ke/n,\qquad Q(k)\le ke'/n .
\]
Delete all negative positions, including \(-n,\ldots,-1\) whose factors
in Eq.~\eqref{weyl} telescope to \(x/(x+n)\).
Each positive weight grows to at least \((1+n/x)w_x\).
Grouping Eq.~\eqref{perm} on the \(d-b_j\) remaining positions by last entry,
keeping the divisor \(d\) in Eq.~\eqref{weyl}, gives
\((d-b_j)/d\ge Z+n\sum w_x/x\ge Z+ne\), where \(Z=\sum_{x>0}w_x\).
Now \(B\) is past release \(1-Z\) less past collection \(Z'-e'\).
Adding the reflected bound and using \(b_j+b_{J+1-j}=d+n\) yields
\(B-e'=A-e=1-Z-Z'\ge n(e+e')+n/d\).
The last two columns release nothing, so the end sweeps are nonnegative too.

\pa{Comparing the sweeps}For \(k\le N\), \(D(N-k,N+M)\) is the squared deviation sum of \(0,\ldots,k\) and \(M\) extra zeros,
\[
 P_M(k)=\frac{k(k+1)(k+2)}{12}+\frac{M k^2(k+1)}{4(M+k+1)} .
\]
The incoming sweep deletes \(k\) equal entries from \(T=t+L+N+1\).
At distance \(u\) from the original mean the loss is \(Tku^2/(T-k)\).
Thus for interior columns with \(v=V(N)\),
\begin{equation}\label{ratio}
 F(k)=\frac{k(T-N)}{N(T-k)},\qquad
 V(k)=v F(k),\qquad I(k)\le I(N)F(k)=(1-v')F(k).
\end{equation}
For the inequality, \(P_M(k)(T-k)/k\) is nondecreasing.
For \(k<N\) the nonzero terms of \(P_M(k)/k\) grow relatively by \(2/(k+1)\)
and \((1+M/(M+k+2))/k\). Both are at least
\(4/(3N)\ge1/(T-k-1)\) since \(M=0\) or \(M\ge(k+2)/2\), and \(T-N\ge3N/4\).

\pa{End columns}For column 1, \(N=3,M=5\) give \(I(1)=3/35,\ I(2)=31/80\).
The mark at \(-3\) releases \(1/9,1/3\) cumulatively. The mark at \(1\) releases immediately. On \([-3,-1]\cup[1,5]\), Eq.~\eqref{weyl} gives \(w_1/w_{-3}=5/27\),
increasing with each further position \(u>6\).
Together they release at least \(1/4,7/16\) of their weight.
All others release at least \(k/3\) of their column total, so \(E\ge eI\).

For column 2, \((t,L,N,M)=(0,3,5,9)\) gives \(v=v'=1/2\).
By Eq.~\eqref{ratio} and reflection \(V\ge I\) throughout. Also \(I(k)\le k/10\)
for \(k\le5\), and \(V'(k)\ge 15k/(2\cdot18\cdot3)\ge k/8\) for \(k\le3\).
Thus \(I(k)\le k/8\) throughout, enough since \(e'=0\).

\pa{All remaining columns}Here \(n\ge14\). Since \(N/n\le2/3\) and
\(N/(T-N)\le4/3\), both \(k/n\) and \(I(k)\) lie in \([0,14F(k)/9]\).
Using \(A=B+e-e'\) and \(B\ge n(e+e')\) gives
\[
 \Delta(k)\ge B(V-I)+(e-e')(k/n-I)
 \ge BF(k)\left(v+v'-1-\frac{14}{9n}\right).
\]
For column 3 and its reflection, \(n=14\) and \(v+v'=5/8+121/233>1+14/(9n)\).
Beyond this pair, \(L,N\ge9,\ n\ge26\). To bound \(v\), deleting \(N\) entries
leaves \(P_t(L)\) and removes \(L^2(2t+L+1)^2N/[4T(T-N)]\).
With \(z=(L+1)/(2t+L+1)\le1/2\), their ratio is
\[
 \frac{1-v}{v}
 =\frac{L+1}{6LN}\,[2L+1-(L-1)z]\,[1+(1+2N/(L+1))z]
 \le\frac{L+1}{4L}\left(1+\frac{3(L+1)}{2N}\right).
\]
The product is concave in \(z\) with positive derivative at \(z=1/2\). Adding the reflected bound with \(L/N+N/L\le5/2\) gives
\[
 \frac1v+\frac1{v'}\le
 2+\frac{5}{9}+\frac{15}{16}\left(\frac{10}{9}\right)^2
 <\frac{15}{4}.
\]
Hence \(v+v'\ge16/15>1+14/(9n)\) by the harmonic mean inequality.
This completes Theorem~\ref{thm}.

\pa{Open question}For \(q=d+1\), can several representations close the gap
between \(d^{10/7}\) and \(d^2\)? For related memory bounds on inversion
see Refs.~\cite{grinko,reverse}.

\pa{Methodology}OpenAI Codex (\mbox{GPT-6 Astra} and \mbox{GPT-6.3 Astra}) assisted with
the constructions, proofs, checks, references and writing. Python checked examples only.
All proofs are analytic.

\end{document}